\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Continuity of the magnetization in Ising chains heavier than the inverse square},pdfauthor={Yan Ru Pei},pdfkeywords={long-range Ising model, continuous phase transition, inverse-square interaction, random-cluster model, Lee-Yang theorem}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cl}{\mathcal C}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\paperdoi}{10.5281/zenodo.25566658}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Continuity of the magnetization in Ising chains\\heavier than the inverse square}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}
\begin{document}
\maketitle

\begin{abstract}
Consider the ferromagnetic Ising chain on \(\Z\) with summable couplings \(J_n\ge0\). If \(n^2J_n\) has a limit in \((0,\infty)\), the spontaneous magnetization jumps at the critical temperature. We prove that it vanishes there if \(n^2J_n\to\infty\), provided that \(J\) lies below a regularly decaying sequence and is comparable to it on a set of distances of positive lower density. This includes \(J_n=n^{-2}\log\log n\), and \(J_n=n^{-2}g(n)\) for every slowly varying \(g\to\infty\). Reflection positivity is not assumed. The proof combines the pressure method of Bhattacharya for the inverse-square chain with a block argument from percolation. What is special to the Ising model is the Lee--Yang theorem. It controls the response of the pressure to the removal of a thin layer of couplings. For the Potts model with \(q\ge3\) states the magnetization can be a discontinuous function of the temperature under the same assumptions, by a theorem of Biskup, Chayes and Crawford.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(J_1,J_2,\dots\ge0\) with \(\sum_nJ_n<\infty\). The Ising chain at inverse temperature \(\beta\ge0\) has spins \(\sigma_i=\pm1\), \(i\in\Z\), and the formal weight \(\exp(\beta\sum_{i<l}J_{l-i}\sigma_i\sigma_l)\). Let
\[
 m^*(\beta)=\av{\sigma_0}^+_\beta,\qquad \beta_c=\inf\{\beta:m^*(\beta)>0\}
\]
be the spontaneous magnetization and the critical point. The borderline for an ordered phase is \(J_n\) of order \(n^{-2}\). There, order at low temperature was proved by Fröhlich and Spencer \cite{FS}, and Aizenman, Chayes, Chayes and Newman \cite{ACCN} proved the jump \(m^*(\beta_c)>0\) that Thouless \cite{Th} had predicted. For \(n^2J_n\to B\in(0,\infty)\) the size of the jump was found recently by Bhattacharya \cite{Bh}.

This paper is about heavier couplings,
\begin{equation}\label{eq:heavy}
 n^2J_n\longrightarrow\infty .
\end{equation}
We know of two results here. If \(J_n\ge cn^{-s}\) for all large \(n\), with \(s<2\), then \(m^*(\beta_c)=0\). By a theorem of Berger \cite[Theorem~5.1]{Be}, the free random-cluster measure has no infinite cluster at its critical point. By Raoufi \cite[Corollary~3]{Ra}, the free and the wired measure of the Ising model agree at every \(\beta\), so the same holds for the wired measure, and this is the claim. The step from the free to the wired measure also follows from the criterion of Aizenman, Duminil-Copin and Sidoravicius \cite[Theorem~1.2]{ADS}. If \(J\) is reflection positive and the random walk with step distribution proportional to \(J\) is transient, then \(m^*(\beta_c)=0\) by \cite[Corollary~1.4]{ADS}. For \(J_n\) of order \(n^{-2}(\log n)^\kappa\) transience means \(\kappa>1\). Closer to the inverse square, for instance for \(J_n=n^{-2}\log\log n\), we know of no earlier result. Wang, Li, Chen and Yao \cite{WLCY} name the transition in this regime as a question for further work. They prove that an ordered phase exists if and only if \(\liminf_N\Phi(N)/\log N>0\), where
\begin{equation}\label{eq:Phi}
 \Phi(N)=\sum_{d\ge1}\min(d,N)J_d ,
\end{equation}
and that the magnetization jumps if also \(\limsup_N\Phi(N)/\log N<\infty\). Under \eqref{eq:heavy} the ratio \(\Phi(N)/\log N\) tends to infinity.

\subsection{Results}

\begin{theorem}\label{thm:envelope}
Assume \eqref{eq:heavy}. Let \(f_1,f_2,\dots>0\), and suppose that there are \(s>1\), \(C<\infty\) and \(u_0\) with
\begin{equation}\label{eq:regular}
 f_v\le C\Bigl(\frac uv\Bigr)^sf_u\qquad\text{for all }v\ge u\ge u_0.
\end{equation}
If \(J_n\le f_n\) for all large \(n\), and \(J_n\ge cf_n\) for some \(c>0\) and all \(n\) in a set of positive lower density, then \(m^*(\beta_c)=0\).
\end{theorem}

If \(f_n=n^{-2}g(n)\) for large \(n\) with \(g\) slowly varying, then \eqref{eq:regular} holds for every \(s<2\) by Potter's bounds \cite[Theorem~1.5.6]{BGT}. So \(m^*(\beta_c)=0\) if, for large \(n\), \(J_n=n^{-2}\log\log n\) or \(J_n=n^{-2}(\log n)^\kappa\) with any \(\kappa>0\). Theorem~\ref{thm:envelope} follows from a condition without any regularity. For \(0<\eps<1\) let \(b^\eps_N\) be the \(\lceil\eps N\rceil\)-th largest of the numbers \(J_1,\dots,J_N\).

\begin{theorem}\label{thm:proportion}
Assume \eqref{eq:heavy} and
\begin{equation}\label{eq:C}
 \inf_{0<\eps<1}\ \liminf_{k\to\infty}\ \frac{\Phi(2^k)}{\eps\sum_{0\le j\le k}4^j\,b^\eps_{2^j}}=0.
\end{equation}
Then \(m^*(\beta_c)=0\).
\end{theorem}

The denominator in \eqref{eq:C} is positive for large \(k\) and tends to infinity, by \eqref{eq:hinf} below. The hypotheses of both theorems are those of the corresponding theorems for independent percolation in \cite[Theorems~1.1 and~1.2]{P3}. That the hypotheses of Theorem~\ref{thm:envelope} imply \eqref{eq:C} is a statement about the sequence \(J\) alone. We repeat its proof from \cite{P3} in Section~\ref{sec:envelope}.

At all other temperatures \(m^*\) is continuous by \cite[Corollary~1]{Ra}, which applies since \(J_n>0\) for all large \(n\). This gives the following.

\begin{corollary}\label{cor:continuous}
Under the hypotheses of Theorem~\ref{thm:envelope} or~\ref{thm:proportion}, \(m^*\) is a continuous function of \(\beta\in[0,\infty)\).
\end{corollary}

Suppose that \(n^2J_n\) has a limit \(B\in[0,\infty]\) and, if \(B=\infty\), that \(J\) itself satisfies \eqref{eq:regular} with some \(s>1\). Then there are three cases. For \(B=0\) there is no ordered phase, since \(\Phi(N)=o(\log N)\) \cite{Bb,WLCY}. For \(0<B<\infty\) there is one, and the magnetization jumps at \(\beta_c\) \cite{FS,ACCN}. For \(B=\infty\) it is continuous. Bäumler and Hutchcroft \cite[pp.~3 and~5]{BH} conjectured such a trichotomy for percolation, without the regularity assumption.

\subsection{Idea of the proof, and where \texorpdfstring{\(q=2\)}{q=2} is used}\label{sec:idea}

Suppose that \(m=m^*(\beta_c)>0\). The proof has two parts, as in \cite{P3}.

\emph{Order gives dense blocks} (Section~\ref{sec:dense}). We remove from \(J\) a layer of couplings of small total mass \(\ell/\beta_c\), at distances up to \(N\). The pressure drops by at least \(m^2\ell\) to first order. The free energy of a block of length \(N\) falls short of \(N\) times the pressure by a deficit, which is at most \(\beta_c\Phi(N)\). At a suitable scale the drop wins, and this bounds the free-boundary correlations inside the block from below. In the random-cluster representation, the block contains a cluster with at least \(\eta N\) points with probability at least \(\eta\), where \(\eta>0\) does not depend on \(N\).

\emph{Dense blocks give order at a smaller \(\beta\)} (Section~\ref{sec:below}). The free random-cluster measure dominates independent blocks joined by independent edges. By \eqref{eq:heavy} two dense clusters at a distance comparable to their size are joined by many edges, however small \(\eta\) is. A renormalization criterion for independent percolation then gives order at some \(\beta<\beta_c\), a contradiction.

Much of this is taken from earlier work. The deficit, its monotonicity, the comparison of two scales and the response of the pressure, with its proof by a field of strength \(2\ell\) and the Lee--Yang theorem, are due to Bhattacharya \cite{Bh}. There they serve to identify the jump for \(n^2J_n\to B\in(0,\infty)\), and the chain is also compared with independent blocks. The strategy of the second part goes back to Berger \cite[Section~5]{Be}: there an infinite cluster of the free random-cluster measure at criticality is excluded by a comparison of finite blocks with independent site-bond percolation. The removed layer, the choice of scale and the renormalization of blocks with a cluster of small positive density are those of \cite{P3} for percolation. What is new is the combination: the pressure method gives dense blocks for the free random-cluster measure at \(\beta_c\), and under \eqref{eq:heavy} such blocks are enough for the comparison.

The random-cluster model with parameter \(q\) contains percolation (\(q=1\)), the Ising model (\(q=2\)) and the \(q\)-state Potts models. The assumption \(q=2\) is essential only for the lower bound \(m^2\ell\) on the response (Lemma~\ref{lem:response}). To compare the magnetization with and without the layer we need a field of strength \(2\ell\). We must then show that the magnetization without the layer is already close to \(m\) in fields much weaker than \(2\ell\). This follows from the Lee--Yang theorem \cite{LY}, by which the magnetization is an analytic function of the field in a half-plane, with positive real part. For \(q=1\) the role of the magnetization is played by \(1-\mathbb E\,e^{-h|\cl_0|}\), where \(\cl_0\) is the cluster of \(0\), and an elementary property of this function replaces the Lee--Yang theorem \cite[Lemma~3.1]{P2}. Given the bound on the response, the rest of the proof works for every real \(q\ge1\). For integers \(q\ge3\) the bound on the response is false in general, and so is the analogue of Corollary~\ref{cor:continuous}. This follows from \cite{BCC}, see Section~\ref{sec:q}.

\section{Notation and inputs}\label{sec:inputs}

A \emph{kernel} is a sequence \(K=(K_d)_{d\ge1}\) with \(K_d\ge0\) and \(\sum_dK_d<\infty\). Its \emph{mass} is \(\sum_dK_d\). The chain above has the kernel \(K=\beta J\). For \(N\ge1\) and \(h\in\mathbb C\) let
\[
 Z_K(N,h)=2^{-N}\sum_{\sigma\in\{\pm1\}^N}\exp\Bigl(\sum_{1\le i<l\le N}K_{l-i}\sigma_i\sigma_l+h\sum_{i=1}^N\sigma_i\Bigr),\qquad Z_K(N)=Z_K(N,0),\quad Z_K(0)=1.
\]
For real \(h\) let \(\av\cdot_{K,\Lambda,h}\) be the corresponding expectation with free boundary condition in a finite \(\Lambda\subset\Z\), and \(\av\cdot^+_{K,\Lambda,h}\) the expectation when all spins outside \(\Lambda\) are \(+1\). Write \(N\) for \(\Lambda=[1,N]\). We omit \(h=0\). For \(h\ge0\) let \(M_K(h)=\lim_{\Lambda\uparrow\Z}\av{\sigma_0}^+_{K,\Lambda,h}\), a decreasing limit, and \(m_K=M_K(0)\). Thus \(m^*(\beta)=m_{\beta J}\). We use the inequalities of Griffiths, Kelly and Sherman (GKS), the FKG inequality and Holley's criterion \cite{Ho}. See \cite[Chapter~3]{FV}, whose proofs apply to summable couplings of any range.

\paragraph{Random-cluster representation.} For a kernel \(K\) and a finite \(\Lambda\subset\Z\) let \(\phi^0_{K,\Lambda}\) be the random-cluster measure on the pairs in \(\Lambda\) with \(q=2\) and \(p_e=1-e^{-2K_e}\), where \(K_e=K_{|x-y|}\) for \(e=\{x,y\}\). Let \(\phi^1_{K,\Lambda}\) be the measure on the pairs that meet \(\Lambda\) in which all points outside \(\Lambda\) are identified. Then \cite{ES}, \cite[Chapters~1--4]{Gr}
\begin{equation}\label{eq:ES}
 \av{\sigma_i\sigma_l}_{K,\Lambda}=\phi^0_{K,\Lambda}(i\leftrightarrow l),\qquad \av{\sigma_i}^+_{K,\Lambda}=\phi^1_{K,\Lambda}(i\leftrightarrow\Lambda^c).
\end{equation}
The measure \(\phi^0_{K,\Lambda}\) increases stochastically with \(K\) and with \(\Lambda\). For \(\Lambda'\subset\Lambda\) the law of the pairs that meet \(\Lambda'\) under \(\phi^0_{K,\Lambda}\) is dominated by \(\phi^1_{K,\Lambda'}\). Given the states of all other pairs, \(e\) is open with probability \(p_e\) if its endpoints are joined without \(e\), and otherwise with probability
\begin{equation}\label{eq:finite}
 \frac{p_e}{p_e+2(1-p_e)}=\tanh K_e\ \ge\ 1-e^{-K_e}.
\end{equation}

\paragraph{Critical point.} By \eqref{eq:finite}, \(\phi^1_{\beta J,\Lambda}\) is dominated by independent percolation with probabilities \(1-e^{-2\beta J_n}\), which has no infinite cluster if \(4\beta\sum_nJ_n<1\). So \(\beta_c>0\). Under \eqref{eq:heavy}, \(\beta_c<\infty\), since independent percolation with probabilities \(1-e^{-\beta J_n}\) has an infinite cluster for large \(\beta\) by \cite{NS} and \cite[Remark~7.1]{P2}. See also \cite[Theorem~1]{WLCY}. For finite \(\Lambda\) the mean \(\av{\sigma_0}^+_{\beta J,\Lambda}\) is continuous and nondecreasing in \(\beta\), and \(m^*\) is the infimum of these functions. So \(m^*\) is right-continuous, and \(m^*(\beta_c)=0\) is the same as continuity at \(\beta_c\).

\paragraph{A percolation criterion.} We use one result on independent percolation.

\begin{proposition}[{\cite[Proposition~6.1]{P2}}]\label{prop:site}
For every \(a>1\) there are \(p_*<1\) and \(D_*<\infty\) with the following property. Let the sites of \(\Z\) be present independently with probability at least \(p_*\). Given the present sites, let the pairs \(\{i,j\}\) of present sites be open independently, with probability at least \(1-\exp(-a/(|i-j|+1)^2)\) if \(|i-j|\ge2\) and at least \(1-e^{-D_*}\) if \(|i-j|=1\). Then there is an infinite cluster with positive probability.
\end{proposition}

It is a form of results of Newman and Schulman \cite{NS} and of Imbrie and Newman \cite{IN}, and its proof in \cite{P2} follows Duminil-Copin, Garban and Tassion \cite{DGT}.

Finally, let \(n_0\) be such that \(J_d>0\) for all \(d\ge n_0\). For large \(N\) at least \(\lceil\eps N\rceil\) of the distances \(d\le N\) are at least \(n_0\). So \eqref{eq:heavy} implies, for every fixed \(\eps<1\),
\begin{equation}\label{eq:hinf}
 N^2b^\eps_N\ \ge\ N^2\min_{n_0\le d\le N}J_d\ \longrightarrow\ \infty\qquad(N\to\infty).
\end{equation}

\section{Pressure, deficit and response}\label{sec:pressure}

\begin{lemma}\label{lem:deficit}
Let \(K\) be a kernel. The limit \(p_K=\lim_NN^{-1}\log Z_K(N)\) exists. The deficit \(c_K(N)=Np_K-\log Z_K(N)\) is nonnegative, nondecreasing in \(N\) and at most \(\sum_d\min(d,N)K_d\).
\end{lemma}

This is \cite[Lemma~S3.1]{Bh}. We include the short proof.

\begin{proof}
Let \(a_N=\log Z_K(N+1)-\log Z_K(N)\). Multiply the couplings of the last spin by \(t\in[0,1]\) and differentiate. With the corresponding expectation \(\av\cdot_{N,t}\),
\[
 a_N=\int_0^1\sum_{d=1}^NK_d\,\av{\sigma_{N+1}\sigma_{N+1-d}}_{N,t}\,\dd t .
\]
By GKS the correlations are nonnegative, and they do not decrease when a site is added at the left end. So \(a_N\ge0\) is nondecreasing in \(N\), and it is at most \(\sum_dK_d\). Hence \(p_K\) exists and is the limit of \(a_N\), and \(c_K(N+1)-c_K(N)=p_K-a_N\ge0\). Since \(c_K(0)=0\), the first two claims follow. For the last one cut \([1,MN]\) into \(M\) blocks of length \(N\). At most \(M\min(d,N)\) pairs at distance \(d\) lie in different blocks. So \(\log Z_K(MN)\le M\log Z_K(N)+M\sum_d\min(d,N)K_d\). Divide by \(M\) and let \(M\to\infty\).
\end{proof}

\begin{lemma}\label{lem:response}
Let \(K\) be a kernel and \(m=m_K\). Let \(0\le D_k\le K\) be kernels with masses \(\ell_k>0\) and \(\ell_k\to0\) as \(k\to\infty\). Then \(p_K-p_{K-D_k}\ge m^2\ell_k-o(\ell_k)\).
\end{lemma}

This is the lower bound in \cite[Theorem~S2.2]{Bh}, and the proof is the one given there. The theorem assumes in addition that the mass of \(D_k\) escapes to infinity, but this is only used for the upper bound. We give the proof in full, since the lemma is the only place where the Lee--Yang theorem enters.

\begin{proof}
\emph{Step 1: pressure and magnetization.} Let \(K\) be any kernel. For real \(h\) let \(p_K(h)=\lim_NN^{-1}\log Z_K(N,h)\). The limit exists, since \(\log Z_K(N,h)\) is even in \(h\), at most \(N(\sum_dK_d+|h|)\), and superadditive in \(N\) by Jensen's inequality and GKS. Let \(Z^+_K(N,h)\) be the partition function with plus boundary condition, that is with the additional factor \(\exp(\sum_{i\le N}\sum_{j\notin[1,N]}K_{|i-j|}\sigma_i)\) in the sum. It satisfies \(|\log Z^+_K(N,h)-\log Z_K(N,h)|\le2\sum_d\min(d,N)K_d=o(N)\). For \(h\ge0\),
\[
 \frac1N\,\partial_h\log Z^+_K(N,h)=\frac1N\sum_{i=1}^N\av{\sigma_i}^+_{K,[1,N],h}.
\]
Every term is at least \(M_K(h)\). If \(R<i\le N-R\) it is at most \(\av{\sigma_0}^+_{K,[-R,R],h}\). Let \(N\to\infty\) and then \(R\to\infty\). The right side tends to \(M_K(h)\) for every \(h\ge0\). By bounded convergence
\begin{equation}\label{eq:pM}
 p_K(h)-p_K(0)=\int_0^hM_K(t)\,\dd t\qquad(h\ge0).
\end{equation}
Moreover \(M_K\) is nondecreasing on \([0,\infty)\) and is an infimum of continuous functions. So it is right-continuous, and \(M_K(h)\to m_K\) as \(h\downarrow0\).

\emph{Step 2: analyticity.} By the Lee--Yang theorem \(Z_K(N,h)=2^{-N}e^{Nh}P(e^{-2h})\) with a polynomial \(P\) of degree \(N\) whose zeros \(\zeta_1,\dots,\zeta_N\) lie on the unit circle. Hence
\[
 f_N(h)=\frac1N\,\partial_h\log Z_K(N,h)=\frac1N\sum_{j=1}^N\frac{\zeta_j+e^{-2h}}{\zeta_j-e^{-2h}}\qquad(\Ree h>0)
\]
is analytic with positive real part, and \(f_N(1)\in[0,1]\). Analytic functions on a half-plane that have positive real part and are bounded at one point form a normal family. By convexity \(f_N(h)\to p_K'(h)\) for all but countably many \(h>0\). So \(f_N\) converges on \(\{\Ree h>0\}\) to an analytic function \(g\) with \(\Ree g\ge0\). By \eqref{eq:pM}, \(g=M_K\) almost everywhere on \((0,\infty)\). As \(M_K\) is monotone and \(g\) is continuous, they agree on \((0,\infty)\). So \(M_K\) extends to an analytic function on \(\{\Ree h>0\}\) with nonnegative real part.

\emph{Step 3: comparison.} Let \(H=K-D\) with \(0\le D\le K\), and let \(\ell\) be the mass of \(D\). For \(h\ge0\)
\begin{equation}\label{eq:shift}
 M_H(h)\le M_K(h)\le M_H(h+2\ell).
\end{equation}
The first inequality is GKS. For the second one take a finite \(\Lambda\) and plus boundary condition. Given the other spins, the field that acts on \(\sigma_i\) for the kernel \(K\) is
\[
 h+\sum_{j\ne i}K_{|i-j|}\sigma_j\ \le\ h+2\ell+\sum_{j\ne i}H_{|i-j|}\sigma_j .
\]
The right side is the field for the kernel \(H\) and \(h+2\ell\). Both sides are nondecreasing in the other spins, and Holley's criterion applies.

\emph{Step 4: weak fields.} Now let \(H_k=K-D_k\), \(a_k=2\ell_k\) and \(g_k(t)=M_{H_k}(a_kt)\). By Step~2, \(g_k\) is analytic on \(\{\Ree t>0\}\) with nonnegative real part. For real \(t\ge1\), \eqref{eq:shift} gives
\[
 m\le M_K(a_k(t-1))\le g_k(t)\le M_K(a_kt)\longrightarrow m .
\]
So \(g_k(t)\to m\) for real \(t\ge1\). The \(g_k\) form a normal family since \(g_k(1)\in[0,1]\). Every limit is analytic and equals \(m\) on \([1,\infty)\), so it is the constant \(m\). Hence
\begin{equation}\label{eq:weak}
 g_k(t)\longrightarrow m\qquad\text{for every }t>0.
\end{equation}

\emph{Step 5: response in a field.} Let \(\Delta_k(h)=p_K(h)-p_{H_k}(h)\). For \(h\ge0\)
\begin{equation}\label{eq:field}
 \Delta_k(h)\ge\ell_k\,M_{H_k}(h)^2 .
\end{equation}
To see this, interpolate by \(K^u=H_k+uD_k\), \(0\le u\le1\), in \([1,N]\) with plus boundary condition. The derivative of \(\log Z^+_{K^u}(N,h)\) in \(u\) is the sum of \((D_k)_{l-i}\av{\sigma_i\sigma_l}^+\) over \(1\le i<l\le N\) and of nonnegative boundary terms. By GKS each correlation is at least its value for \(H_k\), and this is at least \(\av{\sigma_i}^+\av{\sigma_l}^+\ge M_{H_k}(h)^2\). Divide by \(N\) and let \(N\to\infty\).

\emph{Step 6: conclusion.} By \eqref{eq:pM} and \eqref{eq:field}
\[
 \Delta_k(0)=\Delta_k(a_k)-\int_0^{a_k}\bigl(M_K-M_{H_k}\bigr)(h)\,\dd h\ \ge\ \ell_k\,g_k(1)^2-2\ell_k\int_0^1\bigl[M_K(a_kt)-g_k(t)\bigr]\dd t .
\]
The integrand lies in \([0,1]\) and tends to \(0\) for every \(t>0\) by \eqref{eq:weak}. So the integral tends to \(0\), and \(g_k(1)\to m\).
\end{proof}

For \(t<1\) the comparison \eqref{eq:shift} alone gives no useful lower bound on \(g_k(t)\). Without analyticity the magnetization of \(H_k\) could stay well below \(m\) in fields up to a fixed multiple of \(\ell_k\), and then the last integral is not small.

\section{Order gives dense blocks}\label{sec:dense}

The proof below follows \cite[Proposition~4.1]{P3}. The function \(F\) and the comparison of two scales are from \cite[Proposition~S3.2]{Bh}. We say that a kernel \(K\) has \emph{dense blocks} if there are \(\eta>0\) and infinitely many \(N\) such that, with \(\phi^0_{K,[1,N]}\)-probability at least \(\eta\), some cluster has at least \(\eta N\) points.

\begin{proposition}\label{prop:dense}
Assume \eqref{eq:heavy}, \eqref{eq:C} and \(m^*(\beta)>0\). Then \(\beta J\) has dense blocks.
\end{proposition}

\begin{proof}
Let \(K=\beta J\) and \(m=m^*(\beta)\). By \eqref{eq:C} we can fix \(\eps\in(0,1)\) with
\begin{equation}\label{eq:epschoice}
 \liminf_{k\to\infty}\frac{\Phi(2^k)}{\eps\sum_{0\le j\le k}4^jb_{2^j}}<\frac{m^2}{16},\qquad b_N:=b^\eps_N .
\end{equation}

\emph{Choice of scale.} For infinitely many \(N=2^k\)
\begin{equation}\label{eq:scale}
 c_K(N)-c_K(N/2)\le\frac{m^2}8\,\beta\eps N^2b_N .
\end{equation}
Otherwise summation over \(k\) gives \(c_K(2^k)\ge\frac{m^2}8\beta\eps\sum_{j\le k}4^jb_{2^j}-C'\) for all large \(k\), with \(C'\) independent of \(k\). The sum tends to infinity by \eqref{eq:hinf}, and \(c_K(2^k)\le\beta\Phi(2^k)\) by Lemma~\ref{lem:deficit}. So the lower limit in \eqref{eq:epschoice} would be at least \(m^2/8\).

\emph{Removing a layer.} Let \(N\) run through these scales. Let \(D_d=\beta b_N\) for the distances \(d\le N\) with \(J_d\ge b_N\), and \(D_d=0\) otherwise. Then \(D\le K\). At least \(\lceil\eps N\rceil\) distances are used, so the mass \(\ell\) of \(D\) satisfies \(\beta\eps Nb_N\le\ell\le\beta Nb_N\). At least \(\eps N/2\) of these distances exceed \(\eps N/2\). So \(\frac{\eps N}2b_N\le\sum_{d>\eps N/2}J_d\to0\), and \(\ell\to0\). Let \(H=K-D\), \(\Delta=p_K-p_H\) and
\[
 F(n)=\log Z_K(n)-\log Z_H(n)=n\Delta-c_K(n)+c_H(n).
\]
Then \(F\ge0\) by GKS, and \(c_H\) is nondecreasing. By Lemma~\ref{lem:response} and \eqref{eq:scale}, for large \(N\)
\begin{align*}
 F(N)\ \ge\ F(N)-F(N/2)&\ \ge\ \frac N2\,\Delta-\bigl[c_K(N)-c_K(N/2)\bigr]\\
 &\ \ge\ \frac N2\,(1-o(1))\,m^2\,\beta\eps Nb_N-\frac{m^2}8\,\beta\eps N^2b_N\ \ge\ \frac{m^2}4\,\beta\eps N^2b_N .
\end{align*}
On the other hand, interpolation between \(H\) and \(K\) and GKS give
\[
 F(N)\le\sum_{1\le i<l\le N}D_{l-i}\av{\sigma_i\sigma_l}_{K,N}\le\frac{\beta b_N}2\,\Bigl\langle\Bigl(\sum_{i=1}^N\sigma_i\Bigr)^2\Bigr\rangle_{K,N}.
\]
By \eqref{eq:ES} the last expectation is the mean of \(\sum_\cl|\cl|^2\) under \(\phi^0_{K,[1,N]}\), where \(\cl\) runs over the clusters. It is at most \(N^2\) times the mean of \(X\), the largest value of \(|\cl|/N\). So the mean of \(X\) is at least \(m^2\eps/2\). Put \(\eta=m^2\eps/4\). Since \(X\le1\), the probability of \(X\ge\eta\) is at least \(\eta\).
\end{proof}

\section{Dense blocks give order below the threshold}\label{sec:below}

\begin{proposition}\label{prop:below}
Assume \eqref{eq:heavy} and let \(\beta>0\). If \(\beta J\) has dense blocks, then \(m^*(\beta')>0\) for some \(\beta'<\beta\).
\end{proposition}

\begin{proof}
Let \(\eta\) be as in the definition for \(K=\beta J\), and let \(p_*,D_*\) be as in Proposition~\ref{prop:site} for \(a=2\). Choose an integer \(r\) with \((1-\eta)^r<1-p_*\) and put \(\vartheta=\eta/r\). Then choose \(A\) with
\[
 \frac\beta2\,A\vartheta^2\ge\max(2,16D_*),
\]
then \(n_1\) with \(J_d\ge A/d^2\) for \(d\ge n_1\), and then \(N\) as in the definition so large that \(L=rN\) satisfies \(L\ge2n_1/\vartheta\).

\emph{A product measure.} Partition \(\Z\) into translates \((I_i)_{i\in\Z}\) of \([1,L]\) in their natural order, and each \(I_i\) into \(r\) \emph{cells}, intervals of length \(N\). For \(0<\beta'\le\beta\) let \(\mu_{\beta'}\) be the law of the following random graph on \(\Z\). The graphs on the cells are independent, with law \(\phi^0_{\beta'J}\) on each cell. Independently of them, the pairs \(\{x,y\}\) with \(x\) and \(y\) in different \(I_i\) are open independently, with probability \(1-\exp(-\beta'J_{|x-y|})\). Pairs in different cells of the same \(I_i\) are closed.

We claim that \(\phi^0_{\beta'J,\Lambda}\) dominates the restriction of \(\mu_{\beta'}\) to \(\Lambda\), for every finite union \(\Lambda\) of the \(I_i\). Let \(\omega_{\rm in}\) be the configuration of the pairs inside cells, and \(\omega_{\rm out}\) that of the other pairs. Under \(\phi^0_{\beta'J,\Lambda}\), given \(\omega_{\rm out}\), the law of \(\omega_{\rm in}\) is a random-cluster measure on the disjoint union of the cells with some points identified. It dominates the product of the free measures. This holds for every \(\omega_{\rm out}\), so the marginal law of \(\omega_{\rm in}\) dominates this product. Given \(\omega_{\rm in}\), each pair of \(\omega_{\rm out}\) is open with probability at least \(1-\exp(-\beta'J_e)\) whatever the states of the others, by \eqref{eq:finite}. So the conditional law of \(\omega_{\rm out}\) dominates a product measure that does not depend on \(\omega_{\rm in}\). The claim follows.

\emph{Good blocks.} Call \(I_i\) good if the graph on one of its cells has a cluster with at least \(\eta N=\vartheta L\) points. Under \(\mu_{\beta'}\) the blocks are good independently, and for \(\beta'=\beta\) with probability at least \(1-(1-\eta)^r>p_*\). For fixed \(N\) this probability is continuous in \(\beta'\). So we can fix \(\beta'\in(\beta/2,\beta)\) for which it is still larger than \(p_*\). In each good block choose such a cluster \(C_i\) by a fixed rule that depends only on the graphs on the cells of \(I_i\).

\emph{Edges between good blocks.} Given the graphs on the cells, \(C_i\) and \(C_j\) are joined by an open pair independently for different \(\{i,j\}\), with \(\mu_{\beta'}\)-probability \(1-\exp(-\beta'\sum_{x\in C_i,\,y\in C_j}J_{|x-y|})\). If \(|i-j|=d\ge2\), all distances \(|x-y|\) lie in \([L,(d+1)L]\) and are at least \(n_1\). The exponent is at least
\[
 \frac{\beta'A(\vartheta L)^2}{((d+1)L)^2}\ge\frac2{(d+1)^2}.
\]
If \(j=i+1\), remove from \(C_i\) the points among the last \(n_1\) points of \(I_i\). At least \(\vartheta L-n_1\ge\vartheta L/2\) points remain, and their distances to \(C_j\) lie in \([n_1,2L]\). The exponent is at least
\[
 \beta'A\,\frac{(\vartheta L/2)(\vartheta L)}{(2L)^2}=\frac{\beta'A\vartheta^2}8\ge D_* .
\]
These lower bounds do not depend on the graphs on the cells. So the block process dominates the process of Proposition~\ref{prop:site} with \(a=2\) in which the present sites are the good blocks, and there is an infinite cluster under \(\mu_{\beta'}\) with positive probability.

\emph{Conclusion.} So there are \(x\in\Z\) and \(\delta>0\) with \(\mu_{\beta'}(x\leftrightarrow\infty)\ge\delta\). Let \(R>|x|\). For a large union \(\Lambda\) of blocks, the \(\mu_{\beta'}\)-probability that \(x\) is joined to a point outside \([-R,R]\) by open pairs in \(\Lambda\) is at least \(\delta/2\). By the claim and \eqref{eq:ES}
\[
 \frac\delta2\ \le\ \phi^0_{\beta'J,\Lambda}\bigl(x\leftrightarrow[-R,R]^c\bigr)\ \le\ \phi^1_{\beta'J,[-R,R]}\bigl(x\leftrightarrow[-R,R]^c\bigr)=\av{\sigma_x}^+_{\beta'J,[-R,R]} .
\]
As \(R\to\infty\) the right side tends to \(m^*(\beta')\), so \(m^*(\beta')\ge\delta/2>0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proportion}]
If \(m^*(\beta_c)>0\), then \(\beta_cJ\) has dense blocks by Proposition~\ref{prop:dense}. By Proposition~\ref{prop:below} there is \(\beta'<\beta_c\) with \(m^*(\beta')>0\). This contradicts the definition of \(\beta_c\).
\end{proof}

Suppose instead that \(n^2J_n\) has a limit in \((0,\infty)\). Then \eqref{eq:C} holds, since the ratio there is of order \(\eps\), and \(N^2b^\eps_N\) stays bounded below. So the proof of Proposition~\ref{prop:dense} still works, and \(\beta_cJ\) has dense blocks because \(m^*(\beta_c)>0\). The conclusion of Proposition~\ref{prop:below} is then false at \(\beta_c\). Its proof breaks down since \(A\) cannot be chosen large.

\section{From the envelope to the proportion condition}\label{sec:envelope}

\begin{proof}[Proof of Theorem~\ref{thm:envelope}]
We verify \eqref{eq:C}, as in \cite{P3}. Lowering \(s\) we may assume \(1<s<2\). Put \(\rho=2^{2-s}\in(1,2)\). Let the set in the theorem have lower density above \(\delta\in(0,1)\). Discard finitely many of its elements and fix \(X\ge u_0\) such that \(J_n\le f_n\) for \(n\ge X\) and the set lies in \([X,\infty)\). Fix \(i_1\) with \(2^{i_1}\ge X\) such that the set has at least \(\delta M\) elements up to \(M\) for every \(M\ge2^{i_1}\). For \(i\ge i_1\) let \(G_i=4^if_{2^i}\). The constants \(C_1,C_2,\dots\) do not depend on \(k\) or \(r\).

\emph{Upper bound for \(\Phi\).} By \eqref{eq:regular}, \(G_{i+l}\le C\rho^lG_i\) for \(l\ge0\), and \(f_d\le Cf_{2^i}\) for \(2^i<d\le2^{i+1}\). Therefore
\[
 \sum_{d\le2^k}dJ_d\le C_1+2C\sum_{i_1\le i<k}G_i,\qquad
 2^k\sum_{d>2^k}J_d\le C\sum_{l\ge0}2^{-l}G_{k+l}\le C^2G_k\sum_{l\ge0}\Bigl(\frac\rho2\Bigr)^l .
\]
So \(\Phi(2^k)\le C_1+C_2\sum_{i_1\le i\le k}G_i\). For fixed \(r\ge1\) and large \(k\),
\[
 \sum_{i_1\le i\le k}G_i\le\sum_{i_1\le i\le k-r}G_i+\sum_{l=1}^rC\rho^lG_{k-r}\le C_3\,\rho^r\sum_{i_1\le i\le k-r}G_i .
\]

\emph{Lower bound for \(b^\eps\).} Fix \(r\ge1\) and let \(\eps=\delta2^{-r}\). Let \(j\ge i_1+r\) and \(M=2^{j-r}\). Then \(\eps2^j=\delta M\), so \(b^\eps_{2^j}\) is at least the \(\lceil\delta M\rceil\)-th largest of \(J_1,\dots,J_M\). At least \(\delta M\) elements \(d\le M\) of the set have \(J_d\ge cf_d\ge(c/C)f_M\), by \eqref{eq:regular}. Hence \(b^\eps_{2^j}\ge(c/C)f_{2^{j-r}}\), and
\[
 \eps\sum_{0\le j\le k}4^jb^\eps_{2^j}\ \ge\ \delta2^{-r}\,\frac cC\sum_{i_1+r\le j\le k}4^r\,G_{j-r}=\frac{c\delta}C\,2^r\sum_{i_1\le i\le k-r}G_i .
\]
Since \(4^if_{2^i}\ge4^iJ_{2^i}\to\infty\), the last sum tends to infinity with \(k\). Together the two bounds give
\[
 \limsup_{k\to\infty}\frac{\Phi(2^k)}{\eps\sum_{0\le j\le k}4^jb^\eps_{2^j}}\le\frac{C_4}\delta\Bigl(\frac\rho2\Bigr)^r\qquad\text{for }\eps=\delta2^{-r},
\]
which tends to \(0\) as \(r\to\infty\). So \eqref{eq:C} holds, and Theorem~\ref{thm:proportion} applies.
\end{proof}

\section{Other values of \texorpdfstring{\(q\)}{q}, and what is left}\label{sec:q}

For real \(q\ge1\) and a kernel \(K=\beta J\) let \(\phi^0\) and \(\phi^1\) be the free and wired random-cluster measures with \(p_e=1-e^{-K_e}\). (For \(q=2\) this is the convention above with \(K_e\) in place of \(2K_e\).) Let \(\theta_q(\beta)=\phi^1(0\leftrightarrow\infty)\) for the wired measure on \(\Z\). For integer \(q\ge2\) this is the spontaneous magnetization of the Potts model in which equal spins at distance \(d\) have the weight \(e^{\beta J_d}\), normalized to be \(1\) at \(\beta=\infty\).

\paragraph{What carries over.} Assume \eqref{eq:heavy} and \eqref{eq:C}. Suppose that for some \(q>1\) and \(\beta\) the following analogue of Lemma~\ref{lem:response} holds for \(K=\beta J\) and all sequences \(D_k\) as in that lemma:
\begin{equation}\label{eq:qresponse}
 p_K-p_{K-D_k}\ \ge\ \bigl(1-\tfrac1q\bigr)\theta_q(\beta)^2\,\ell_k-o(\ell_k),
\end{equation}
where \(p_K\) is the pressure per site of the free random-cluster model with the weight \(\prod_e(e^{K_e}-1)^{\omega_e}e^{-K_e/q}\,q^{\#\text{clusters}-\#\text{points}}\). Then Sections~\ref{sec:dense} and~\ref{sec:below} apply with \(q\) in place of \(2\) and show that \(\theta_q(\beta)>0\) implies \(\theta_q(\beta')>0\) for some \(\beta'<\beta\). Indeed the derivative of the logarithm of the partition function in \(K_e\), \(e=\{i,l\}\), is \((1-\frac1q)\phi^0(i\leftrightarrow l)\), so Lemma~\ref{lem:deficit} and the comparison of scales are unchanged. The lower bound in \eqref{eq:finite} becomes
\[
 \frac{p_e}{p_e+q(1-p_e)}\ \ge\ 1-e^{-K_e/q}.
\]
With \(y=e^{-K_e/q}\) this says \(1+(q-1)y^q\ge qy^{q-1}\), which is the inequality of the weighted arithmetic and geometric means.

\paragraph{What is special to \(q=2\).} So the question is \eqref{eq:qresponse}. For \(q=1\), with the mean number of edges minus vertices plus components in place of the pressure, it is \cite[Lemma~3.1]{P2}. For \(q=2\) it is Lemma~\ref{lem:response}. Its proof is written for spins with two values. The analyticity in Step~2 comes from the Lee--Yang theorem, and we know no substitute for it when \(q\) is not \(1\) or \(2\). For integers \(q\ge3\) the bound \eqref{eq:qresponse} is false in general, as we show next. For non-integer \(q>1\) we do not know whether it holds.

\paragraph{What is false for \(q\ge3\).} Let \(q\ge3\) be an integer and \(J_n=n^{-s}\) with \(1<s<2\). These couplings satisfy all hypotheses of Theorem~\ref{thm:envelope}. Biskup, Chayes and Crawford \cite[Theorem~3.4 and Lemma~4.12]{BCC} proved that if \(s\) is close enough to \(1\), depending on \(q\), then \(\theta_q\) jumps at some \(\beta_t\), from a value close to \(0\) to one that is not. So the analogue of Corollary~\ref{cor:continuous} is false for every \(q\ge3\). The normalized energy density \((1-\frac1q)\sum_dJ_d\,\phi^0(0\leftrightarrow d)/\sum_dJ_d\) also jumps at \(\beta_t\), and by the infrared bound in their proof it is close to \(0\) for \(\beta<\beta_t\). Let \(K=\beta_tJ\) and \(D_k=\eps_kK\) with \(\eps_k\downarrow0\). Then the left side of \eqref{eq:qresponse}, divided by \(\ell_k\), tends to the left derivative of \(\beta\mapsto p_{\beta J}\) at \(\beta_t\) divided by \(\sum_nJ_n\). This is the limit of the normalized energy density as \(\beta\uparrow\beta_t\), and it is close to \(0\). But \(\theta_q(\beta_t)\) is not, since \(\theta_q\) is right-continuous. So \eqref{eq:qresponse} is false as well.

We do not know whether \(\beta_t\) is the critical point \(\inf\{\beta:\theta_q(\beta)>0\}\); compare the discussion in \cite[Section~3.5]{BCC}. So for \(q\ge3\) the results of \cite{BCC} do not decide whether the magnetization vanishes at the critical point itself. For \(J_n\sim n^{-s}\), \(1<s<2\), and every \(q\ge1\), the free measure has no infinite cluster at its own critical point \cite[Theorem~1.6]{Be}.

\paragraph{Kernels not covered.} For the Ising model we do not know whether \eqref{eq:heavy} alone implies \(m^*(\beta_c)=0\). Condition \eqref{eq:C} fails, for instance, if the largest couplings sit on a set of distances of density zero and carry all but a vanishing proportion of \(\Phi\). Some kernels of this kind are treated for percolation in \cite{P3}. We have not tried to carry over those arguments. The class with \(\liminf\Phi(N)/\log N>0\) and \(\limsup\Phi(N)/\log N=\infty\), about which \cite{WLCY} ask, is larger still.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}